\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}
\usepackage[utf8]{inputenc}
\usepackage{amssymb}
\usepackage[margin=1.1in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\newcommand{\spn}[1]{\langle #1\rangle}

\newcommand{\F}{\mathfrak F}
\newcommand{\N}{\mathfrak N}
\newcommand{\w}{\mathrm w^{*}}
\newcommand{\core}{\operatorname{Core}}

\title[Sylow normalizers and saturation]{A nonsaturated formation defined by\\ Sylow normalizers}
\author{Chris Ozols}
\date{December 24, 2026}

\begin{document}

\begin{abstract}
We give a negative answer to Problem 20.112 of the Kourovka Notebook, posed by A.~F.~Vasil'ev and T.~I.~Vasil'eva. Let $\F$ be the hereditary saturated formation of finite groups of nilpotent length at most three. We construct a group $G$ of order $11^7\cdot120$ such that every Sylow normalizer in its Frattini quotient is $\F$-subnormal in that quotient. In $G$ the normalizer of a Sylow $5$-subgroup is not $\F$-subnormal. Thus $\w\F$ need not be saturated. The answer has been checked in Lean~4. The proofs were found by AI systems, as described in Section~\ref{sec:provenance}.
\end{abstract}

\maketitle

\section{Introduction}

A.~F.~Vasil'ev and T.~I.~Vasil'eva ask the following question in Problem 20.112 of the Kourovka Notebook~\cite[p.~179]{Kou}.
\begin{quote}
Let $\mathfrak{F}$ be a hereditary saturated formation and let ${\rm w}^{*}\mathfrak{F}$ denote the class of all
finite groups $G$ for which
$\pi(G)\subseteq\pi(\mathfrak{F})$ and the normalizers of all Sylow subgroups of $G$ are $\mathfrak{F}$-subnormal in $G$.
It is known that ${\rm w}^{*}\mathfrak{F}$ is a formation.
Must ${\rm w}^{*}\mathfrak{F}$ be a~saturated formation?
\end{quote}
The answer is no. All groups are finite. Write $\N^r$ for the class of groups $X$ with a series $1=X_0\le X_1\le\cdots\le X_r=X$ in which each $X_i$ is normal in $X$ and each $X_i/X_{i-1}$ is nilpotent. The Frattini subgroup $\Phi(X)$ is the intersection of the maximal subgroups of $X$.

\begin{theorem}\label{thm:main}
Let $\F=\N^3$. Then $\F$ is a hereditary saturated formation. There is a group $G$ of order $11^7\cdot120$ with
\[
 G/\Phi(G)\in\w\F,\qquad G\notin\w\F.
\]
In particular, $\w\F$ is not saturated.
\end{theorem}

Vasil'ev~\cite[Definition~4.2 and Problem~4.4]{V18} asked when the resulting formation is saturated, allowing the primes in the normalizer condition to range over a prescribed set. For a hereditary saturated formation $\F$, he proved that $\w\F=\F$ if every member of $\F$ has a Sylow tower, or if $\F\subseteq\N^2$ \cite[Theorems~A and~B]{V18}. Vasil'ev, Vasil'eva and Melchenko~\cite[Theorem~3.4]{VVM} proved the equality when every member of $\F$ is solvable and has $p$-length at most one for every prime $p$. See also \cite[Theorem~2]{VVK}.

Vasil'ev~\cite[Example~4.1]{V18} used a faithful irreducible $S_4$-module over $\mathbf F_3$ to show that $\w\N^3\ne\N^3$ (see also \cite[Example~2.1]{VVM}). This does not decide whether $\w\N^3$ is saturated. We use such a module $W$ over $\mathbf F_{11}$. In our example a Sylow $5$-subgroup $C$ of $G$ centralizes a direct factor $W\rtimes S_4$ modulo $\Phi(G)$. On $\Phi(G)$, a second copy of $W$, the group $C$ acts without nonzero fixed points. We show that the only maximal chain from $N_G(C)$ to $G$ fails the condition for $\N^3$-subnormality at its first step.

\section{The formation and subnormality}

A \emph{formation} $\F$ is a nonempty class of groups closed under homomorphic images and such that $X/(D_1\cap D_2)\in\F$ whenever $D_i\unlhd X$ and $X/D_i\in\F$ for $i=1,2$. It is \emph{hereditary} if it is closed under subgroups, and \emph{saturated} if $X/\Phi(X)\in\F$ implies $X\in\F$. We write $\pi(X)$ for the set of prime divisors of $|X|$ and $\pi(\F)$ for the union of these sets over $X\in\F$.

We use the Sylow theorems and the criterion that a finite group is nilpotent if and only if all its Sylow subgroups are normal \cite[Theorems~5.2, 5.6 and~6.18, Corollary~5.9]{Mil}.

\begin{lemma}\label{lem:formation}
For $r\ge1$, $\N^r$ is a hereditary saturated formation closed under finite direct products, and $\pi(\N^r)$ is the set of all primes.
\end{lemma}
\begin{proof}
Nilpotence is preserved under subgroups, quotients and finite direct products. Indeed, intersecting a central series with a subgroup, taking its image in a quotient, or taking termwise products of central series padded with repetitions gives a central series in each case. Applying the same operations to the series defining $\N^r$ gives factors which are respectively subgroups, images or direct products of the original factors. Thus $\N^r$ has the same closure properties. Since $X/(D_1\cap D_2)$ embeds in $X/D_1\times X/D_2$ by the diagonal map, this proves the formation property. All cyclic groups belong to $\N^r$.

Suppose $X/\Phi\in\N^r$, where $\Phi=\Phi(X)$. Lift a series for $X/\Phi$ to
$\Phi\le X_1\le\cdots\le X_r=X$. Let $P$ be a Sylow $p$-subgroup of $X_1$. Then $P\Phi/\Phi$ is a $p$-group of index prime to $p$ in $X_1/\Phi$, since $[X_1:P\Phi]$ divides $[X_1:P]$. It is characteristic there by nilpotence, so $P\Phi\unlhd X$. Every $X$-conjugate of $P$ is therefore a Sylow $p$-subgroup of $P\Phi$ and is conjugate to $P$ in $P\Phi$. Hence
\[
 X=(P\Phi)N_X(P)=\Phi N_X(P).
\]
If $N_X(P)$ were proper, a maximal subgroup containing it would also contain $\Phi$, a contradiction. Thus every Sylow subgroup of $X_1$ is normal in $X$, so $X_1$ is nilpotent. Replacing $\Phi$ by $1$ gives the required series.
\end{proof}

For $Y\le Z$, let $\core_Z(Y)$ denote the largest normal subgroup of $Z$ contained in $Y$, equivalently the intersection of its conjugates. We use the maximal chain definition of $\F$-subnormality \cite[p.~66]{V18}. Thus $H$ is \emph{$\F$-subnormal} in $X$ if $H=X$ or there is a chain
\[
 H=H_0<H_1<\cdots<H_m=X
\]
in which $H_{i-1}$ is maximal in $H_i$ and $H_i/\core_{H_i}(H_{i-1})\in\F$ for every $i$. To see the equivalence with the formulation in \cite{V18}, let $Z^{\F}$ be the intersection of all normal subgroups of $Z$ with quotient in $\F$. By the formation property $Z/Z^{\F}\in\F$. Thus $Z^{\F}\le Y$ holds exactly when $Z/\core_Z(Y)\in\F$, since $Z^{\F}$ is normal and $\F$ is closed under quotients.

\begin{lemma}\label{lem:chain}
Let $\F$ be a hereditary formation, $D\unlhd X$ and $X/D\in\F$. If $D\le H\le X$, then $H$ is $\F$-subnormal in $X$.
\end{lemma}
\begin{proof}
In any maximal chain from $H$ to $X$, each step $Y<Z$ has $D\le\core_Z(Y)$. Thus $Z/\core_Z(Y)$ is an image of $Z/D\le X/D$, as required.
\end{proof}

For the rest of the proof let $\F=\N^3$. We will use
\begin{equation}\label{eq:s4}
 S_4\in\F,\qquad S_4\notin\N^2.
\end{equation}
Indeed, the identity and the three double transpositions form a normal four-group $V_4$, and $1\le V_4\le A_4\le S_4$ has abelian factors. If $D\unlhd S_4$ and $S_4/D$ is nilpotent, the images of the transpositions lie in its unique Sylow $2$-subgroup. They generate the quotient, so it is a $2$-group. Thus $D$ contains all $3$-cycles, and hence a subgroup of order three on each of the four possible supports. These are Sylow $3$-subgroups of $D$ since $9\nmid24$, so $D$ is not nilpotent.

\begin{lemma}\label{lem:affine}
Let $V$ be a nonzero finite-dimensional vector space over $\mathbf F_p$ and let $J$ be a group of order prime to $p$ acting faithfully and irreducibly on $V$. In $L=V\rtimes J$ the subgroup $J$ is maximal with trivial core, and $\Phi(L)=1$. If $L\in\F$, then $J\in\N^2$.
\end{lemma}
\begin{proof}
Every subgroup $Y$ containing $J$ equals $(Y\cap V)J$. Since the field is prime, $Y\cap V$ is a subspace, and it is $J$-invariant. Irreducibility gives maximality. Faithfulness gives $C_L(V)=V$. If $D\unlhd L$ and $D\le J$, then $[D,V]\le D\cap V=1$, so $D\le V$ and $D=1$. The conjugates of $J$ are maximal and their intersection is trivial, proving $\Phi(L)=1$.

If $A$ is nilpotent and normal in $L$, its Sylow subgroups are characteristic in $A$, hence normal in $L$. For a Sylow $q$-subgroup $B$ of $A$ with $q\ne p$ we have $[B,V]\le B\cap V=1$, whence $B\le C_L(V)=V$ and $B=1$. Thus $A$ is a $p$-group and lies in the unique Sylow $p$-subgroup $V$ of $L$. If $L\in\F$, take $A$ to be the first term after $1$ in a series defining $\F$. Then $L/A\in\N^2$, so its image $L/V\simeq J$ belongs to $\N^2$.
\end{proof}

\section{The group and its Frattini quotient}\label{sec:group}

Put $k=\mathbf F_{11}$, $S=S_4$, and let $S$ act by permuting coordinates on
\[
 W=\{(x_1,x_2,x_3,x_4)\in k^4\mid x_1+x_2+x_3+x_4=0\}.
\]
Since $4\ne0$ in $k$, the space $k^4$ is the direct sum of $W$ and the line of constant vectors. The latter is fixed pointwise, so the action on $W$ is faithful. Let $x$ be a nonzero vector in an invariant subspace of $W$. Then $x_i\ne x_j$ for some $i,j$. Subtracting $(i\,j)x$ from $x$ gives $(x_i-x_j)(e_i-e_j)$. Thus the subspace contains $e_i-e_j$ and all its translates, including the basis $e_1-e_4,e_2-e_4,e_3-e_4$ of $W$. This proves irreducibility.

On $R=k\times W\times W$ define multiplication by
\[
 (t,u,n)(t',u',n')=(t+t',u+u',n+n'+tu').
\]
In a product of three triples either association adds $tu'+tu''+t'u''$ to $n+n'+n''$. The identity is $(0,0,0)$ and the inverse of $(t,u,n)$ is $(-t,-u,-n+tu)$. With $[x,y]=xyx^{-1}y^{-1}$ we obtain
\begin{equation}\label{eq:comm}
 [(t,u,n),(t',u',n')]=(0,0,tu'-t'u).
\end{equation}
Thus $N=\{(0,0,n)\mid n\in W\}$ is central in $R$ and equals $[R,R]$, since we can take $t=1$ and $t'=0$.

Let $C=\spn c$ be cyclic of order five and put $H=C\times S$. Define an action of $H$ on $R$ by
\[
 c(t,u,n)=(3t,u,3n),\qquad s(t,u,n)=(t,su,sn)\quad(s\in S).
\]
The action of $c$ commutes with that of $S$, and $3$ has order five in $k^\times$ since $3^5=243\equiv1\pmod{11}$. The maps are automorphisms, since they are bijective and send the term $tu'$ to $3tu'$ and $t(su')$, respectively. Set
\[
 G=R\rtimes H,\qquad |G|=11^{1+3+3}\cdot5\cdot24=11^7\cdot120.
\]

\begin{lemma}\label{lem:phi}
We have $\Phi(G)=N$ and
\[
 G/N\simeq Q_1\times Q_2,\qquad Q_1=k^+\rtimes C,\qquad Q_2=W\rtimes S,
\]
where $k^+$ is the additive group of $k$.
\end{lemma}
\begin{proof}
The subgroup $N$ is normal in $G$ since it is central in $R$ and invariant under $H$. If a maximal subgroup $D$ of $G$ did not contain $N$, then $G=DN$ and $R=(D\cap R)N$. Centrality in $R$ would give
\[
 N=[R,R]=[D\cap R,D\cap R]\le D,
\]
a contradiction. Thus $N\le\Phi(G)$.

The rule $(t,u,n)c^i s\mapsto ((t,c^i),(u,s))$ gives a surjection onto $Q_1\times Q_2$ with kernel $N$, since the term $tu'$ occurs only in the last coordinate of $R$. Both factors have trivial Frattini subgroup by Lemma~\ref{lem:affine}, using the faithful one-dimensional action of $C$ on $k$ and the action of $S$ on $W$. The inverse image of a maximal subgroup under a surjection is maximal by subgroup correspondence. Hence $\Phi(G)$ maps trivially to both factors and is contained in $N$.
\end{proof}

\section{The Sylow normalizers}

For any semidirect product $X=A\rtimes J$ and $P\le J$ we have
\begin{equation}\label{eq:norm}
 N_X(P)=C_A(P)\rtimes N_J(P).
\end{equation}
Indeed, the projection of a normalizing element $aj$ to $J$ normalizes $P$. Thus $a$ normalizes $P$ as well, and $[a,P]\le A\cap P=1$. The reverse inclusion follows from the definitions.

\begin{lemma}\label{lem:quotient}
The group $Q=Q_1\times Q_2$ of Lemma~\ref{lem:phi} belongs to $\w\F$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:formation} the condition on primes holds. Since $|Q|=11^4\cdot120$, we need only consider $11,5,2,3$. Conjugation carries the chains defining $\F$-subnormality to such chains, so one Sylow subgroup for each prime suffices.

The Sylow $11$-subgroup $k^+\times W$ is normal, so its normalizer is $Q$. For $5$ take $C$ in the first factor. Its normalizer is $C\times Q_2$ by \eqref{eq:norm}, since $3t=t$ implies $t=0$. Now $Q/Q_2\simeq Q_1$ has abelian normal subgroup $k^+$ with cyclic quotient, so $Q/Q_2\in\N^2\subseteq\F$. Lemma~\ref{lem:chain} with $D=Q_2$ applies.

For $p=2,3$ take a Sylow $p$-subgroup $P$ of $S$ in the second factor. It is Sylow in $Q$ since $[Q:S]=11^4\cdot5$. Put $T=N_S(P)$. For $p=2$, $P$ has index three in $S$ and is not normal, since a normal Sylow $2$-subgroup would contain all transpositions and hence all of $S$. Thus $T=P$. For $p=3$, $P$ is generated by a $3$-cycle. Its normalizer preserves the support of the cycle, and every permutation of the support conjugates the cycle to itself or its inverse. Thus $T\simeq S_3$. In both cases $T\in\N^2$, using $A_3\unlhd S_3$ for the second case.

By \eqref{eq:norm},
\[
 N_Q(P)=Q_1\times(C_W(P)\rtimes T)\le B=Q_1\times(W\rtimes T).
\]
Since $W$ is abelian and $T\in\N^2$, lifting a series for $T$ and adjoining $1$ gives $W\rtimes T\in\F$. Hence $B\in\F$ by Lemma~\ref{lem:formation}. Lemma~\ref{lem:chain} with $D=1$ gives $\F$-subnormality of $N_Q(P)$ in $B$. Also $B$ contains the kernel of the projection $Q\to S$, and $S\in\F$ by \eqref{eq:s4}. So the same lemma gives $\F$-subnormality of $B$ in $Q$. Concatenating the two chains proves the assertion.
\end{proof}

\begin{lemma}\label{lem:only}
Let $M=N_G(C)$ and $K=NM$. The only maximal chain from $M$ to $G$ is $M<K<G$, and $K/\core_K(M)\simeq N\rtimes H$ with the given action of $H$ on $N$.
\end{lemma}
\begin{proof}
Since $C$ is central in $H$, formula~\eqref{eq:norm} gives
\[
 M=N_G(C)=U\rtimes H,\qquad U=C_R(C)=\{(0,u,0)\mid u\in W\}.
\]
Indeed, the fixed point equations are $3t=t$ and $3n=n$. Thus $K=(N\times U)\rtimes H$. The subgroup $U$ is normal in $K$, since $N$ centralizes it and $H$ preserves it. We have
\[
 K/U\simeq N\rtimes H,\qquad M/U\simeq H.
\]
On $N\simeq W$ the element $c^i s$ acts as $3^i s$. The action is irreducible already under $S$. It is faithful since the scalar group of order five intersects the image of $S$ of order $24$ trivially. As $11\nmid |H|$, Lemma~\ref{lem:affine} shows that $M/U$ is maximal in $K/U$ with trivial core. Thus $M$ is maximal in $K$, and $\core_K(M)=U$ since every normal subgroup of $K$ contained in $M$ maps trivially to $K/U$.

Since $[G:K]=[R:N\times U]=11$, the subgroup $K$ is maximal in $G$. Suppose $M\le Y\le G$ and $Y\not\le K$. Write an element of $Y\setminus K$ as $(t,u,n)h$ with $h\in H$. Then $t\ne0$ and $(t,u,n)\in Y$ since $H\le M$. For every $v\in W$, \eqref{eq:comm} gives
\[
 [(t,u,n),(0,v,0)]=(0,0,tv)\in Y
\]
because $U\le Y$. As $tW=W$, this gives $N\le Y$, so $K\le Y$ and $Y=G$. Thus every proper subgroup containing $M$ lies in $K$, proving uniqueness.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Lemma~\ref{lem:formation} applies to $\F=\N^3$, and Lemmas~\ref{lem:phi} and~\ref{lem:quotient} give $G/\Phi(G)\in\w\F$. Since $H$ maps onto $S_4$, we have $H\notin\N^2$ by \eqref{eq:s4}. Hence $N\rtimes H\notin\F$ by Lemma~\ref{lem:affine}. With $M$ and $K$ as in Lemma~\ref{lem:only}, we obtain
\[
 K/\core_K(M)\simeq N\rtimes H\notin\F.
\]
Every maximal chain from $M$ to $G$ starts with $M<K$, so $M=N_G(C)$ is not $\F$-subnormal in $G$. Since $5$ divides $|G|$ only once, $C$ is a Sylow $5$-subgroup, so $G\notin\w\F$.
\end{proof}

\section{Formal verification and provenance}\label{sec:provenance}

\subsection*{Lean}
Theorem~\ref{thm:main} has been checked in Lean~4 (version 4.35.0) with Mathlib (commit \texttt{56a00585}). The formal statement has no hypotheses. It asserts that $\N^3$ is a hereditary saturated formation and that $\w\N^3$ is not saturated. It also specifies the group $G$ of order $11^7\cdot120$ by the multiplication given in Section~\ref{sec:group}, and asserts that $\Phi(G)=[R,R]$, that $G/\Phi(G)\in\w\N^3$, that $N_G(C)$ is not $\N^3$-subnormal in $G$, and that $G\notin\w\N^3$. There $\F$-subnormality is defined by maximal chains with $H_i^{\F}\le H_{i-1}$, the formulation in~\cite{V18}. The proof uses only the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. It uses the same group and differs in some steps. In particular, it does not use Lemma~\ref{lem:only}. Instead it shows that a certain element of $\Phi(G)$ outside $N_G(C)$ lies in $Y^{\F}$ for every subgroup $Y$ that contains this element and $N_G(C)$. Lemma~\ref{lem:only} itself has not been formalized. The files are available at \url{https://coldharvest.io/run/173}.

\subsection*{Use of AI}
The mathematics in this paper was produced by AI systems, as follows.
\begin{itemize}
\item Claude Opus 5.6 (Anthropic) outlined the construction and proof strategy, using the cube rotation representation of $S_4$ and a different formation $\F$.
\item GPT-6.3 Astra (OpenAI), given that outline, wrote and criticized the proof in run 173 of ColdHarvest, a public record of AI attempts on open problems. The outline and the proof are both on that page, \url{https://coldharvest.io/run/173}.
\item GPT-6.3 Astra wrote the Lean proof. In separate sessions, the same model compared the formal statement with the problem.
\item GPT-6.3 Astra drafted the text of this paper from those sources. Claude Opus 5.6 checked the draft and also compared the formal statement with the problem.
\end{itemize}
The author built ColdHarvest and directed the work. To our knowledge, no human expert has checked the proofs.

\subsection*{Earlier work}
The results of \cite{V18,VVM,VVK} give positive answers in the cases described in the introduction. The formation property stated in the problem is proved in \cite[Theorem~2.4(2)]{VVM} and \cite[Theorem~1(2)(e)]{VVK}. We found no earlier answer to Problem 20.112 in full generality in searches through December 24, 2026, but those searches were not exhaustive. The edition of the Kourovka Notebook dated December 14, 2026 lists the problem without a solution. We would be glad to hear of any work that we missed.

\end{document}